\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The presentations <x,t | x\^{}m, [x\^{}u, t x\^{}v t\^{}-1]> have a relation gap exactly when the orders of x\^{}u and x\^{}v are coprime and greater than one},
  pdfauthor={GPT-6 (OpenAI), Codex; Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\CC}{\mathbf C}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tX}{\widetilde X}
\newcommand{\tY}{\widetilde Y}

\title{The presentations \(\langle x,t\mid x^m,\,[x^u,tx^vt^{-1}]\rangle\)\\ have a relation gap exactly when\\ the orders of \(x^u\) and \(x^v\) are coprime\\ and greater than one}
\author{GPT-6 (OpenAI), Codex;\\ Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
For integers \(m\geq1\), \(u\) and \(v\) let \(G\) be the group with the presentation \(\langle x,t\mid x^m,\,[x^u,tx^vt^{-1}]\rangle\), and let \(q\) and \(p\) be the orders of \(x^u\) and \(x^v\) in the cyclic group of order \(m\). Bartholdi, Bridson, Mikhailov and Nicholson have solved the relation gap problem with these presentations: if \(p\) and \(q\) are
coprime and greater than one, and \(m=pq\), then the relation module is cyclic, but \(G\) is not a one-relator group. We treat all cases. The second homology of \(G\) is cyclic of order \(\gcd(p,q)\), the relation module is cyclic if and only if \(p\) and \(q\) are coprime, and there is a relation gap if and only if in addition both are greater than one. Free products of presentations with this
property have a relation gap as well. We determine the least Euler characteristics of the finite two-dimensional complexes with fundamental group \(G\), and of the finite complexes with this group that satisfy Wall's condition \(D(2)\). They differ exactly in the cases with a relation gap. In these cases there is a complex with six cells that satisfies \(D(2)\) and is not homotopy equivalent
to any two-dimensional complex, finite or infinite. Two-dimensional complexes are excluded by a theorem that is proved with towers of coverings, as in the work of Adams, Howie and OpenAI: if \(Y\) is a two-dimensional complex with a nonzero local system \(V\) of finite-dimensional vector spaces such that \(H_2(Y;V)=0\), then every finitely generated subgroup of \(\pi_1(Y)\) with finite
abelianization acts trivially on~\(V\), and if \(\pi_1(Y)\) is locally indicable, then \(Y\) is aspherical. We also show that this theorem cannot decide whether the free products that Bridson and Tweedale proposed have a relation gap.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(G=F/N\), where \(F\) is a free group of finite rank and \(N\) is the normal closure of a finite set. The \emph{relation module} of the presentation is the \(\ZZ G\)-module \(M=N/[N,N]\). If \(N\) is the normal closure of \(r\) elements, then \(M\) is generated by \(r\) elements. The presentation has a \emph{relation gap} if \(N\) needs more normal generators than \(M\) needs generators. The question whether
there is a relation gap goes back to the work of Gruenberg \cite{Gruenberg1976} and is Problem~B15 in \cite{Wall1979}; see \cite{Harlander2018} for a survey. In October 2026 Bartholdi, Bridson, Mikhailov and Nicholson \cite{BBMN} answered it with the presentations
\[
\langle x,t\mid x^{pq},\,[x^p,tx^qt^{-1}]\rangle
\]
with coprime integers \(p,q\geq2\). They belong to a family with three parameters, which contains for \(u=v=1\) the groups \(Q_m\) from which Bridson and Tweedale \cite{BridsonTweedale2007} had constructed candidates for a relation gap. We determine what happens in the whole family.

Here \([g,h]=ghg^{-1}h^{-1}\). A connected finite CW complex \(X\) with universal cover \(\tX\) satisfies Wall's condition \(D(2)\) if
\begin{equation}\label{eq:D2}
H_i(\tX;\ZZ)=0\ \text{ for } i>2,\qquad H^3(X;L)=0\ \text{ for all }\ZZ[\pi_1(X)]\text{-modules }L.
\end{equation}
Wall asked in 1965 whether such a complex is homotopy equivalent to a finite complex of dimension at most two \cite{Wall1965}. OpenAI gave a negative answer on 6 October 2026 \cite{OpenAIWall}. Examples with six cells are in \cite{BBMN} and, with another group and another method, in the work of Ivanov \cite{Ivanov2026}. Six is the least possible number \cite[Proposition~2.7]{Ivanov2026}.

\begin{maintheorem}\label{thm:A}
Let \(m\geq1\), \(u\) and \(v\) be integers, and
\[
G=\langle x,t\mid x^m,\,[x^u,tx^vt^{-1}]\rangle=F/N .
\]
Let \(q=m/\gcd(m,u)\) and \(p=m/\gcd(m,v)\) be the orders of \(x^u\) and \(x^v\) in the cyclic group of order \(m\) generated by \(x\), and let \(d=\gcd(p,q)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{A:a} The group \(G\) is virtually free, and \(H_2(G;\ZZ)\cong\ZZ/d\).
\item\label{A:b} The relation module \(M=N/[N,N]\) has the coinvariants \(M_G\cong\ZZ\oplus\ZZ/d\), and it is cyclic if and only if \(d=1\).
\item\label{A:c} The group \(N\) is the normal closure of one element if and only if \(p=1\) or \(q=1\). So the presentation has a relation gap if and only if \(p,q>1\) and \(d=1\).
\item\label{A:d} The least Euler characteristic of a finite connected complex of dimension at most two with fundamental group \(G\) is \(1\) if \(p,q>1\), and \(0\) otherwise.
\item\label{A:e} The least Euler characteristic of a finite connected complex with fundamental group \(G\) that satisfies \(D(2)\) is \(0\) if \(d=1\), and \(1\) otherwise.
\item\label{A:f} If \(p,q>1\) and \(d=1\), there is a complex with fundamental group \(G\) and six cells that satisfies \(D(2)\) and is not homotopy equivalent to any CW complex of dimension at most two, finite or infinite.
\end{enumerate}
\end{maintheorem}

For coprime \(p,q\geq2\) and \(m=pq\), \(u=p\), \(v=q\) the statements on the relation module, on one-relator groups, and on the complex with six cells are in \cite{BBMN}; the bound for the Euler characteristic of finite two-dimensional complexes is derived there from a statement in \cite{OpenAIWall}. We follow their construction of the generator of \(M\). That there is no relation gap if \(p\) and \(q\) have
a common factor also follows from \(H_2(G;\ZZ)\neq0\) by \cite[Lemma~2.2]{BridsonTweedale2007}. Theorem~\ref{thm:A} and part~\ref{B:a} of Theorem~\ref{thm:B} were first written down by GPT-6 (OpenAI) in Codex in December 2026 \cite[Theorems~8.6 and~8.2]{GPT6}.

Two-dimensional complexes are excluded by the following theorem, for which we give a complete proof. A group is \emph{locally indicable} if each of its nontrivial finitely generated subgroups has an infinite abelianization.

\begin{maintheorem}\label{thm:B}
Let \(Y\) be a connected CW complex of dimension at most two, finite or infinite, and let \(V\neq0\) be a local system of finite-dimensional vector spaces over a field \(k\) on \(Y\) such that \(H_2(Y;V)=0\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{B:a} Every finitely generated subgroup of \(\pi_1(Y)\) with finite abelianization acts trivially on \(V\). In particular, all elements of finite order act trivially.
\item\label{B:b} If \(\pi_1(Y)\) is locally indicable, then \(Y\) is aspherical. By~\ref{B:a} the group \(\pi_1(Y)\) is locally indicable if it acts faithfully on~\(V\).
\end{enumerate}
\end{maintheorem}

For finite complexes \(Y\) and local systems of rank one over \(\CC\) part~\ref{B:a} is \cite[Theorem~2.2 and Corollary~2.3]{OpenAIWall}. Our proof is a version of the one given there. It uses towers of infinite cyclic coverings, as in the work of Howie \cite[Section~3]{Howie1981}; for constant coefficients the step from a complex to its infinite cyclic covering is due to Adams
\cite[Section~1]{Adams1955}. Howie proved with the same method that a finitely generated subgroup of \(\pi_1(Y)\) with finite abelianization is contained in a finitely generated perfect subgroup if \(H_2(Y;\ZZ)=0\) and \(H_1(Y;\ZZ)\) is torsion-free \cite{Howie1981b}. Part~\ref{B:b} is due to Howie and Schneebeli for constant coefficients, and can be deduced from their results in general \cite[Theorem~3]{HowieSchneebeli1983}.
More is known by now about the complexes in~\ref{B:b}, see Remark~\ref{rem:towers}.

In the form of an inequality, part~\ref{B:a} says the following.

\begin{maincorollary}\label{cor:C}
Let \(G\) be a group, and let \(V\) be a representation of \(G\) of finite dimension \(r\) over a field on which some finitely generated subgroup with finite abelianization, for example some element of finite order, acts nontrivially. Then every finite connected CW complex \(Y\) of dimension at most two with fundamental group \(G\) satisfies
\[
\chi(Y)>\frac{\dim H_0(G;V)-\dim H_1(G;V)}{r}.
\]
\end{maincorollary}

The same inequality with \(\geq\) holds for all \(V\), since \(\dim H_2(Y;V)\geq0\). The gain is small, but it is exactly what one needs for the groups in Theorem~\ref{thm:A}, and also for their free products.

\begin{maincorollary}\label{cor:D}
Let \(F/N\) be the free product of \(s\geq1\) presentations as in Theorem~\textup{\ref{thm:A}}, whose parameters may be different, such that in each of them \(p\) and \(q\) are coprime and greater than one. Then the relation module of \(F/N\) needs exactly \(s\) generators, but \(N\) is not the normal closure of \(s\) elements. The wedge of the corresponding complexes in Theorem~\textup{\ref{thm:A}\ref{A:f}} satisfies \(D(2)\) and is not homotopy
equivalent to any CW complex of dimension at most two.
\end{maincorollary}

These presentations have \(2s\) relators. We do not know how many of them are needed, and whether relation gaps can be arbitrarily large. Section~\ref{sec:products} shows that Theorem~\ref{thm:B} gives the bound \(s+1\) and nothing more, even if it is applied to coverings. The same holds for the free products in \cite{GruenbergLinnell2008} and for the free products \(Q_m*Q_n\) in \cite{BridsonTweedale2007}: no nonzero local system of finite rank on any
covering of a complex \(Y\) with such a group and with \(\chi(Y)=0\) has vanishing second homology (Proposition~\ref{prop:limits}).

\paragraph{The idea.} Let \(q,p>1\). The group \(G\) is the fundamental group of a graph of finite groups with two vertices, which carry the cyclic group of order \(m\) and the product \(C_q\times C_p\), and with two edges. All second homology of \(G\) comes from \(H_2(C_q\times C_p;\ZZ)=\ZZ/d\), and this group is the obstruction to a cyclic
relation module. If it vanishes, one can write down a generator. On the other hand, \(x\) has finite order, and there is a character of \(G\) that is not trivial on \(x\) and for which the homology of \(G\) vanishes in the degrees \(0\) and~\(1\). By Theorem~\ref{thm:B} a two-dimensional complex with this group has twisted homology in degree~\(2\), so that its Euler
characteristic is positive, and it cannot come from one relator.

\section{The group}\label{sec:group}

Let \(e=m/q\) and \(f=m/p\). The powers \(x^u\) and \(x^e\) generate the same subgroup of the cyclic group of order \(m\), and so do \(x^v\) and \(x^f\). Two elements commute if and only if the cyclic subgroups that they generate commute elementwise. So in the presence of the relator \(x^m\) the relator \([x^u,tx^vt^{-1}]\) can be replaced by \([x^e,tx^ft^{-1}]\), and
\(N\) does not change. Let
\[
a=x^e,\qquad b=tx^ft^{-1}.
\]

\begin{lemma}\label{lem:graph}
The group \(G\) is the fundamental group of the graph of groups with two vertices, whose groups are \(\langle x\rangle\cong C_m\) and \(\langle a\rangle\times\langle b\rangle\cong C_q\times C_p\), and with two edges joining them, whose groups are \(C_q=\langle a\rangle\), embedded in \(C_m\) by \(a\mapsto x^e\), and \(C_p=\langle b\rangle\), embedded in
\(C_m\) by \(b\mapsto x^f\). In particular, \(a\) and \(b\) generate a subgroup \(C_q\times C_p\) of \(G\), and \(x\) has the order \(m\).
\end{lemma}

\begin{proof}
Choose the first edge as a maximal tree, and let \(t\) be the stable letter of the second one. The fundamental group of the graph of groups has the generators \(x,a,b,t\) and the relations \(x^m=1\), \(a^q=b^p=[a,b]=1\), \(a=x^e\), \(b=tx^ft^{-1}\) \cite[I.5.1]{Serre}. Eliminate \(a\) and \(b\). The relations \(a^q=1\) and \(b^p=1\) become consequences of
\(x^m=1\), and we obtain the presentation of \(G\). The groups of the vertices embed in the fundamental group \cite[I.5.2]{Serre}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}\ref{A:a}]
The fundamental group of a finite graph of finite groups is virtually free \cite[II.2.6]{Serre}. Its homology is given by a Mayer--Vietoris sequence \cite[VII.9]{Brown1982}, in which we need the terms
\begin{multline*}
H_2(C_q)\oplus H_2(C_p)\to H_2(C_m)\oplus H_2(C_q\times C_p)\to H_2(G)\\
\to H_1(C_q)\oplus H_1(C_p)\to H_1(C_m)\oplus H_1(C_q\times C_p)
\end{multline*}
with coefficients in \(\ZZ\). Finite cyclic groups have no second homology. The last map is injective, since its second component is, up to signs, the isomorphism \(C_q\oplus C_p\to C_q\times C_p\). Therefore \(H_2(G;\ZZ)\cong H_2(C_q\times C_p;\ZZ)\cong C_q\otimes C_p\cong\ZZ/d\).
\end{proof}

From the presentation we see that \(H_1(G;\ZZ)\cong\ZZ\oplus\ZZ/m\). If \(d=1\), the homomorphism \(G\to C_m\) with \(x\mapsto x\) and \(t\mapsto1\) is injective on the groups of the vertices. So \(G\) is the semidirect product of \(C_m\) and a free group, whose rank is \(e+f-m/(pq)\), as one sees from the Euler characteristic \(\frac1m+\frac1{pq}-\frac1q-\frac1p\) of \(G\). For \(m=pq\) this is the rank \(p+q-1\) in \cite{BBMN}.

\section{The relation module}\label{sec:module}

Let \(R=\ZZ G\), and let \(X\) be the presentation complex of \(\langle x,t\mid x^m,[a,b]\rangle\). The cellular chain complex of its universal cover is
\[
R^2\xrightarrow{\ \partial_2\ }R^2\xrightarrow{\ \partial_1\ }R,
\]
a complex of left \(R\)-modules with \(\partial_1(y,z)=y(x-1)+z(t-1)\). The covering of the \(1\)-skeleton of \(X\) that belongs to \(N\) is the \(1\)-skeleton of the universal cover, so the relation module is \(M\cong\ker\partial_1=\im\partial_2\). For \(n\geq1\) and an element \(c\) let \(S_n(c)=1+c+\dots+c^{n-1}\). By Fox's rules \cite{Fox1953} the two relators have the
boundaries
\[
D=(S_m(x),0),\qquad E=\bigl((1-b)S_e(x)+(a-1)tS_f(x),\ (a-1)(1-b)\bigr),
\]
because \(a\) and \(b\) commute in \(G\). So \(M=RD+RE\). Let
\[
\alpha=S_q(a),\qquad \beta=S_p(b),\qquad \gamma=S_q(b).
\]
Then \(\alpha(a-1)=0\), \(\beta(b-1)=0\), \(\alpha S_e(x)=S_m(x)\), and \(\beta tS_f(x)=tS_p(x^f)S_f(x)=tS_m(x)\). The elements \(a\) and \(b\) generate a commutative subring of \(R\), and we get
\begin{equation}\label{eq:AE}
aD=D,\qquad \alpha E=(1-b)D,\qquad \beta E=(a-1)tD .
\end{equation}

\begin{proposition}\label{prop:coinvariants}
We have \(M_G\cong\ZZ\oplus\ZZ/d\). If \(M\) is cyclic, then \(d=1\).
\end{proposition}

\begin{proof}
Let \(I\) be the augmentation ideal of \(R\). From \(0\to M\to R^2\to I\to0\) and \(0\to I\to R\to\ZZ\to0\) one obtains the exact sequence
\[
0\to H_2(G;\ZZ)\to M_G\to(R^2)_G=\ZZ^2 .
\]
The last map sends the classes of \(D\) and \(E\) to \((m,0)\) and \((0,0)\), so its image is isomorphic to \(\ZZ\), and the sequence gives \(M_G\cong\ZZ\oplus\ZZ/d\) by Theorem~\ref{thm:A}\ref{A:a}. The coinvariants of a cyclic module form a cyclic group.
\end{proof}

\begin{proposition}\label{prop:cyclic}
Let \(d=1\). Choose an integer \(\ell\geq0\) such that \(q\) divides \(1+\ell p\), and let
\[
\Delta=\sum_{\substack{i,j\geq0\\ i+j\leq q-2}}a^ib^j,\qquad w=D-\Delta(1+\ell\beta)E .
\]
Then \(M=Rw\).
\end{proposition}

\begin{proof}
For \(q=1\) we have \(a=1\) and \(\Delta=0\), and~\eqref{eq:AE} gives \(E=\alpha E=(1-b)D\), so \(M=RD\). Let \(q\geq2\). From \((a-b)\sum_{i+j=n}a^ib^j=a^{n+1}-b^{n+1}\) we get
\begin{equation}\label{eq:Delta}
(a-b)\Delta=\sum_{n=1}^{q-1}(a^n-b^n)=\alpha-\gamma .
\end{equation}
Since \(aD=D\), it follows that \((1-b)\Delta D=(a-b)\Delta D=(\alpha-\gamma)D=(q-\gamma)D\). With~\eqref{eq:AE} and \(\beta(1-b)=0\), \(\beta^2=p\beta\) this gives
\begin{align*}
\alpha w&=qD-\Delta(1+\ell\beta)(1-b)D=qD-(1-b)\Delta D=\gamma D,\\
\beta w&=\beta D-(1+\ell p)\Delta\beta E=\beta D-(1+\ell p)\Delta(a-1)tD .
\end{align*}
We compute in the module \(M/Rw\). There \(\gamma D=0\). Multiplication by \(1-b\) gives \((1-b^q)D=0\). Since also \(b^p=1\), and \(p\) and \(q\) are coprime, \(bD=D\). So \(0=\gamma D=qD\), and \(\beta D=pD\). As \(q\) divides \(1+\ell p\), the second equation becomes \(pD=0\). Hence \(D=0\). Now~\eqref{eq:AE} says that \(\alpha E=\beta E=0\), and \(w=0\) gives \(\Delta E=0\). By~\eqref{eq:Delta}
we get \(\gamma E=\alpha E-(a-b)\Delta E=0\). As before this implies \(bE=E\) and \(qE=0\), and \(\beta E=0\) becomes \(pE=0\). So \(E=0\), and \(M/Rw=0\).
\end{proof}

Propositions~\ref{prop:coinvariants} and~\ref{prop:cyclic} prove part~\ref{A:b} of Theorem~\ref{thm:A}. For \(m=pq\), \(e=p\) and \(f=q\) the generator \(w\) is the one of \cite{BBMN}.

\section{Local systems on two-dimensional complexes}\label{sec:tower}

In this section \(k\) is a field, and all local systems consist of finite-dimensional vector spaces over \(k\). The proofs hold word for word if \(k\) is a division ring. In a complex of dimension two the second homology with coefficients in a local system is the space of cycles of degree two. So if it vanishes, it vanishes for all subcomplexes.

\begin{lemma}\label{lem:cover}
Let \(A\) be a finite connected simplicial complex of dimension at most two with a local system \(V\), let \(\hat A\to A\) be a connected infinite cyclic covering, and let \(\hat V\) be the pullback of \(V\). If \(H_2(A;V)=0\), then \(H_2(\hat A;\hat V)=0\).
\end{lemma}

\begin{proof}
Let \(z\) be a generator of the group of deck transformations. The chain complex \(C_*(\hat A;\hat V)\) consists of free modules of finite rank over \(k[z,z^{-1}]\), and reduction modulo \(z-1\) gives \(C_*(A;V)\). If \(c\) is a cycle of degree two, its reduction is a cycle, hence \(0\). So \(c=(z-1)c'\), and \(c'\) is a cycle, since \(z-1\) is not a zero
divisor on the free module \(C_1(\hat A;\hat V)\). Therefore \(c\) is divisible by all powers of \(z-1\), and \(c=0\).
\end{proof}

\begin{lemma}\label{lem:tower}
Let \(Y\) be a connected simplicial complex of dimension at most two with a local system \(V\neq0\) such that \(H_2(Y;V)=0\), and let \(\varphi\colon K\to Y\) be a simplicial map from a finite connected simplicial complex with \(H_1(K;\QQ)=0\). Then there are a finite connected simplicial complex \(A\) of dimension at most two and simplicial maps \(g\colon K\to A\), \(h\colon A\to Y\) with
\(\varphi=hg\) such that \(H_1(A;\QQ)=0\), \(H_2(A;k)=0\), and \(\pi_1(A)\) acts trivially on \(h^*V\).
\end{lemma}

\begin{proof}
We construct finite connected simplicial complexes \(A_0,A_1,\dots\) of dimension at most two with simplicial maps \(h_i\colon A_i\to Y\) and surjective simplicial maps \(g_i\colon K\to A_i\) such that \(\varphi=h_ig_i\) and \(H_2(A_i;h_i^*V)=0\). Let \(A_0=\varphi(K)\). Let \(A_i\) be given. If \(H_1(A_i;\QQ)=0\), we stop. Otherwise there is an epimorphism
\(\pi_1(A_i)\to\ZZ\). Let \(\hat A\to A_i\) be the corresponding infinite cyclic covering with its lifted simplicial structure. Since \(H_1(K;\QQ)=0\), the map \(g_i\) lifts to a simplicial map \(g_{i+1}\colon K\to\hat A\). Let \(A_{i+1}\) be its image, and let \(h_{i+1}\) be the composite \(A_{i+1}\to A_i\to Y\). By Lemma~\ref{lem:cover} we have
\(H_2(A_{i+1};h_{i+1}^*V)=0\).

The projection \(A_{i+1}\to A_i\) is surjective, because \(g_i\) is. If \(A_{i+1}\) did not have more simplices than \(A_i\), the projection would be an isomorphism of simplicial complexes, and its inverse would be a section of the covering \(\hat A\to A_i\). But a connected covering of degree greater than one has no section. So the number of simplices grows with every step. It is bounded by the
number of simplices of \(K\), and the construction stops.

Let \(A\) be the last complex, \(h\) its map to \(Y\), and \(r\) the rank of \(V\). Since \(H_1(A;\QQ)=0\), we have \(\chi(A)\geq1\), and
\[
r\leq r\chi(A)=\dim_kH_0(A;h^*V)-\dim_kH_1(A;h^*V)\leq\dim_kH_0(A;h^*V)\leq r .
\]
So \(H_0(A;h^*V)\) has dimension \(r\), which means that \(\pi_1(A)\) acts trivially on \(h^*V\). Therefore \(H_2(A;k)^r\cong H_2(A;h^*V)=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
We may assume that \(Y\) is a simplicial complex \cite[Theorem~2C.5]{Hatcher}.

\ref{B:a} Let \(H\subset\pi_1(Y)\) be generated by \(h_1,\dots,h_n\), and let its abelianization be finite. Then for every \(i\) some power \(h_i^{n_i}\) with \(n_i>0\) is equal to a product of commutators of words in \(h_1,\dots,h_n\). Let \(K\) be the finite two-dimensional complex with one vertex, \(n\) edges, and \(n\) faces that correspond to these relations. Then \(H_1(K;\QQ)=0\), and there is
a map \(K\to Y\) that sends the edges to loops in the classes \(h_i\), so that \(H\) is the image of \(\pi_1(K)\). We replace \(K\) by a homotopy equivalent finite simplicial complex, and the map by a simplicial map. By Lemma~\ref{lem:tower} it factors through a complex \(A\) whose fundamental group acts trivially on the pullback of \(V\). So \(H\) acts trivially on \(V\). A finite cyclic
group is finitely generated and has a finite abelianization.

\ref{B:b} Let \(\pi_1(Y)\) be locally indicable, and let \(\tY\) be the universal cover of \(Y\). Every element of \(H_2(\tY;\ZZ)=\pi_2(Y)\) is given by a simplicial map \(\varphi\colon K\to Y\), where \(K\) is a triangulated \(2\)-sphere. Let \(\varphi=hg\) as in Lemma~\ref{lem:tower}. The image of \(\pi_1(A)\) in \(\pi_1(Y)\) is finitely generated, and its abelianization is finite because
\(H_1(A;\QQ)=0\). So it is trivial, and \(h\) lifts to \(\tY\). Hence the image of the given element in \(H_2(\tY;k)\) comes from \(H_2(A;k)=0\), and the map \(H_2(\tY;\ZZ)\otimes k\to H_2(\tY;k)\) is zero. It is injective by the universal coefficient theorem. Since \(H_2(\tY;\ZZ)\) is a subgroup of the
free abelian group \(C_2(\tY)\), it is free abelian, and so it is \(0\). Therefore \(\tY\) is contractible.

If \(\pi_1(Y)\) acts faithfully on \(V\), then by~\ref{B:a} none of its nontrivial finitely generated subgroups has a finite abelianization.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
The homology of \(Y\) with coefficients in \(V\) agrees with that of \(G\) in the degrees \(0\) and \(1\), and \(H_2(Y;V)\neq0\) by Theorem~\ref{thm:B}\ref{B:a}. So \(r\chi(Y)=\dim H_0(G;V)-\dim H_1(G;V)+\dim H_2(Y;V)>\dim H_0(G;V)-\dim H_1(G;V)\).
\end{proof}

\begin{remark}\label{rem:towers}
Results of December 2026 say more about the complexes in Theorem~\ref{thm:B}\ref{B:b}. A tower over \(Y\) is a composite of inclusions of subcomplexes and of coverings. Wise studies the complexes \(Y\) such that for every tower \(A\to Y\) with \(A\) finite and connected either \(\chi(A)\leq0\) or \(A\) is contractible. He proves that \(Y\) has this property if the same alternative holds for all finite connected
subcomplexes \(A\) of two-dimensional complexes that are homotopy equivalent to \(Y\), and that \(\pi_1(Y)\) is then coherent: all its finitely generated subgroups are finitely presented \cite[Theorems~1.3 and~2.1]{Wise2026}. The complexes in Theorem~\ref{thm:B}\ref{B:b} have the property. For let \(W\) be homotopy equivalent to \(Y\), and let \(A\) be a finite connected subcomplex of \(W\) with \(\chi(A)>0\). As at the end of the proof of
Lemma~\ref{lem:tower} we get \(H_0(A;V)=V\) and \(H_1(A;V)=0\). So \(H_1(A;k)=0\), the group \(\pi_1(A)\) has a finite abelianization, and its image in \(\pi_1(W)\) is trivial. Hence \(A\) is isomorphic to a subcomplex of the contractible universal cover of \(W\), and so it is contractible \cite[Lemma~2.1]{BIKM2026}. The cited results rest on OpenAI's solution of nonsingular systems of equations over groups
\cite{OpenAIHowie}. That \(Y\) is aspherical and \(\pi_1(Y)\) is locally indicable if the alternative holds for towers of infinite cyclic coverings is shown with the method of this section by Avramidi and L\"uck \cite[Lemmas~5.6 and~5.7]{AvramidiLueck2026}.
\end{remark}

\section{Euler characteristics}\label{sec:euler}

We prove the remaining parts of Theorem~\ref{thm:A}. Since \(H_1(G;\ZZ)\) has rank one, a finite connected complex \(W\) with fundamental group \(G\) and \(H_i(W;\QQ)=0\) for \(i>2\) satisfies
\begin{equation}\label{eq:euler}
\chi(W)=\dim H_2(W;\QQ)\geq0 .
\end{equation}

\emph{The case \(p=1\) or \(q=1\).} Then \(x^f=x^m\) or \(x^e=x^m\), the relator \([x^e,tx^ft^{-1}]\) is a consequence of \(x^m\), and \(N\) is the normal closure of \(x^m\). The presentation complex of \(\langle x,t\mid x^m\rangle\) has Euler characteristic \(0\), which is the least possible value in~\ref{A:d} and~\ref{A:e} by~\eqref{eq:euler}. Here \(d=1\).

\emph{Two-dimensional complexes for \(p,q>1\).} Let \(\xi\in\CC\) be a primitive \(m\)-th root of unity, and let \(\rho\colon G\to\CC^\times\) be the character with \(\rho(x)=\xi\) and \(\rho(t)=1\). It respects the relations. We denote by \(\CC_\rho\) the corresponding local system of rank one. In the complex \(\CC_\rho\otimes_RC_*(\tX)\) the differential \(\partial_1\) becomes
\((\xi-1,0)\), the row \(D\) becomes \(0\), and \(E\) becomes
\begin{equation}\label{eq:rowE}
\bigl(0,\ (\xi^e-1)(1-\xi^f)\bigr),
\end{equation}
since \((1-\xi^f)S_e(\xi)+(\xi^e-1)S_f(\xi)=0\). The numbers \(\xi^e\) and \(\xi^f\) have the orders \(q\) and \(p\), so the second coordinate in~\eqref{eq:rowE} is not zero. Hence
\begin{equation}\label{eq:rho}
H_0(G;\CC_\rho)=H_1(G;\CC_\rho)=0,\qquad\dim H_2(X;\CC_\rho)=1 .
\end{equation}
Since \(x\) has finite order and \(\rho(x)\neq1\), Corollary~\ref{cor:C} says that \(\chi(Y)>0\) for every finite connected complex \(Y\) of dimension at most two with fundamental group \(G\). The presentation complex \(X\) has Euler characteristic \(1\). This proves~\ref{A:d}.

If \(N\) were the normal closure of one element, then \(G\) would be the fundamental group of a complex with one vertex, two edges and one face, whose Euler characteristic is \(0\). This proves~\ref{A:c}, with part~\ref{A:b}. Another proof that \(G\) is not a one-relator group is as in \cite{BBMN}: by a theorem of Newman \cite[Section~3]{Newman1973} the centralizer of a nontrivial element of a
one-relator group with torsion is cyclic. But the centralizer of \(a\) contains \(x\) and \(b\), and these elements generate the amalgamated product of \(C_m\) and \(C_q\times C_p\) along \(C_q\). If \(q<m\), this group is infinite and has torsion, and if \(q=m\), then \(p\) divides \(q\), and it is \(C_q\times C_p\). In both cases it is not cyclic.

\emph{Complexes that satisfy \(D(2)\).} Let \(W\) be a finite connected complex with fundamental group \(G\) that satisfies~\eqref{eq:D2}, let \(C_*=C_*(\widetilde W)\), and \(U=\partial_3(C_3)\subset C_2\). The map \(\partial_3\colon C_3\to U\) is a cocycle with values in the module \(U\). By~\eqref{eq:D2} it is a coboundary: there is a homomorphism \(\sigma\colon C_2\to U\) with \(\sigma\partial_3=\partial_3\). So \(\sigma\) is a retraction of
\(C_2\) onto \(U\), and \(U\) and \(C_2/U\) are projective. Since \(H_i(C_*)=0\) for \(i>2\), the complex \(\cdots\to C_4\to C_3\to U\to0\) is exact and splits. Therefore \(C_*\) is homotopy equivalent to \(C_2/U\to C_1\to C_0\). It follows that \(H_i(W;\ZZ)=0\) for \(i>2\), and that \(H_2(W;\ZZ)\) is a subgroup of the free abelian group \((C_2/U)_G\). By Hopf's theorem \(H_2(W;\ZZ)\to H_2(G;\ZZ)=\ZZ/d\) is
surjective. If \(d>1\), then \(H_2(W;\ZZ)\) is not zero and free, and \(\chi(W)\geq1\) by~\eqref{eq:euler}. The presentation complex has Euler characteristic~\(1\).

\emph{The complex with six cells.} Let \(p,q>1\) and \(d=1\). Let \(\epsilon_1,\epsilon_2\) be the basis of \(C_2(\tX)=R^2\) with \(\partial_2\epsilon_1=D\) and \(\partial_2\epsilon_2=E\). Let \(\epsilon_1'=\epsilon_1-\Delta(1+\ell\beta)\epsilon_2\), so that \(\partial_2\epsilon_1'=w\). By Proposition~\ref{prop:cyclic} there is a \(\lambda\in R\) with \(E=\lambda w\). Let
\(\epsilon_2'=\epsilon_2-\lambda\epsilon_1'\). Then \(\epsilon_1',\epsilon_2'\) is a basis of \(R^2\), and \(\partial_2\epsilon_2'=0\). By Hurewicz's theorem \(\epsilon_2'\) is the class of a map from the \(2\)-sphere to \(\tX\). Let \(X'\) be the complex that arises from \(X\) by attaching a \(3\)-cell along the image of this map in \(X\). In the universal cover of \(X'\) the differential
\(\partial_3\colon R\to R^2\) sends \(1\) to the element \(\epsilon_2'\) of a basis. So it is a split injection, and \(X'\) satisfies \(D(2)\). Its cells are one vertex, two edges, two faces and one \(3\)-cell, and \(\chi(X')=0\). This completes the proof of~\ref{A:e}.

Since \(\partial_3\) is a split injection, it remains injective after tensoring with \(\CC_\rho\), and the image of \(\epsilon_2'\) spans the one-dimensional space \(H_2(X;\CC_\rho)\). So
\begin{equation}\label{eq:six}
H_2(X';\CC_\rho)=0 .
\end{equation}
If \(X'\) were homotopy equivalent to a CW complex of dimension at most two, then the element \(x\) of finite order would act trivially on \(\CC_\rho\) by Theorem~\ref{thm:B}\ref{B:a}. This is not so, and~\ref{A:f} is proved.\qed

\section{Free products}\label{sec:products}

Let \(G=G_1*\dots*G_s\), where each \(G_i\) is a group as in Theorem~\ref{thm:A}, with parameters that may depend on \(i\). Let \(F/N\) be the free product of the presentations. It has \(2s\) generators and \(2s\) relators.

\begin{lemma}\label{lem:products}
Let \(V\) be a representation of \(G\) of finite dimension \(r\) over a field. Then
\[
\dim H_1(G;V)-\dim H_0(G;V)\geq(s-1)r .
\]
If \(Y\) is a finite connected complex of dimension at most two with fundamental group \(G\), then \(\dim H_2(Y;V)\geq(\chi(Y)+s-1)r\).
\end{lemma}

\begin{proof}
Let \(s=1\), and write \(V_{H}\) for the coinvariants of a subgroup \(H\). Lemma~\ref{lem:graph} gives an exact sequence
\[
H_1(G;V)\to V_{\langle a\rangle}\oplus V_{\langle b\rangle}\to V_{\langle x\rangle}\oplus V_{\langle a,b\rangle}\to H_0(G;V)\to0 .
\]
Since \(a\) is a power of \(x\), we have \(\dim V_{\langle a\rangle}\geq\dim V_{\langle x\rangle}\), and \(\dim V_{\langle b\rangle}\geq\dim V_{\langle a,b\rangle}\). This proves the first inequality for \(s=1\). In general, a free product has the exact sequence
\begin{equation}\label{eq:mv}
0\to\bigoplus_iH_1(G_i;V)\to H_1(G;V)\to V^{s-1}\to\bigoplus_iH_0(G_i;V)\to H_0(G;V)\to0,
\end{equation}
and we count dimensions. The homology of \(Y\) agrees with that of \(G\) in the degrees \(0\) and \(1\), and the alternating sum of the dimensions of \(H_i(Y;V)\) is \(r\chi(Y)\). This gives the second inequality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
The relation module of \(F/N\) is the direct sum of the modules \(\ZZ G\otimes_{\ZZ G_i}M_i\), where \(M_i\) is the relation module of \(G_i\). By Theorem~\ref{thm:A}\ref{A:b} each \(M_i\) is cyclic, and the coinvariants of the sum are isomorphic to \(\ZZ^s\). So the relation module needs exactly \(s\) generators. Let \(\rho\colon G\to\CC^\times\) be the character that restricts on each \(G_i\) to the
character of~\eqref{eq:rho}. Then \(H_0(G;\CC_\rho)=0\), and \(\dim H_1(G;\CC_\rho)=s-1\) by~\eqref{eq:mv}. By Corollary~\ref{cor:C} every finite connected complex of dimension at most two with fundamental group \(G\) has an Euler characteristic greater than \(1-s\). If \(N\) were the normal closure of \(s\) elements, there would be such a complex with one vertex, \(2s\) edges and \(s\) faces, and its Euler characteristic
would be \(1-s\).

Let \(X'\) be the wedge of the complexes \(X_i'\) in Theorem~\ref{thm:A}\ref{A:f}. In its universal cover the differential \(\partial_3\) is the direct sum of the modules \(\ZZ G\otimes_{\ZZ G_i}(-)\) of split injections, so \(X'\) satisfies \(D(2)\). By~\eqref{eq:six} we have \(H_2(X';\CC_\rho)=0\). Since \(\rho\) is not trivial on elements of finite order, \(X'\) is not homotopy equivalent to a complex of dimension at most two
by Theorem~\ref{thm:B}\ref{B:a}.
\end{proof}

In the situation of Corollary~\ref{cor:D} the group \(N\) needs at least \(s+1\) and at most \(2s\) normal generators. By Lemma~\ref{lem:products} no other representation \(V\) in Corollary~\ref{cor:C} gives a better lower bound. The following proposition shows that one cannot gain anything from coverings either. Ivanov has made the same observation for local systems on the finite coverings of a complex with his group \cite[Proposition~5.4]{Ivanov2026}.

\begin{proposition}\label{prop:limits}
Let \(G\) be a free product of \(s\geq1\) groups as in Theorem~\textup{\ref{thm:A}}, and let \(Y\) be a finite connected complex of dimension at most two with fundamental group \(G\) and \(\chi(Y)\geq2-s\). Then \(H_2(Y';V)\neq0\) for every connected covering \(Y'\) of \(Y\), finite or infinite, and every local system \(V\neq0\) of finite-dimensional vector spaces over a field on \(Y'\).
\end{proposition}

\begin{proof}
For a subgroup \(H\) of \(G\) let \(Y_H\) be the covering with \(\pi_1(Y_H)=H\). Let \(k\) be the field.

\emph{Finite coverings.} If \(H\) has finite index \(n\), then \(H_2(Y_H;V)\cong H_2(Y;V')\), where \(V'\) is the induced representation, of dimension \(nr\). By Lemma~\ref{lem:products} the dimension is at least \((\chi(Y)+s-1)nr\geq nr>0\).

\emph{Reduction to torsion.} Assume that \(H_2(Y_H;V)=0\) for some \(H\) and some \(V\neq0\). Let \(T\) be the subgroup of \(H\) that is generated by the elements of finite order. It is normal, and by Theorem~\ref{thm:B}\ref{B:a} it acts trivially on \(V\). The group \(H\) acts with finite stabilizers on the tree that belongs to the graph of groups of \(G\), and every element of finite order has a fixed point. So \(T\) is
generated by the stabilizers of the vertices, and \(\Gamma=H/T\) is the fundamental group of a graph, a free group \cite[I.5.4]{Serre}. Consider the complex \(C_*=V\otimes_kC_*(Y_T;k)\) of \(k\Gamma\)-modules with diagonal action. Its modules are free, and \(k\otimes_{k\Gamma}C_*\) is the chain complex of \(Y_H\) with coefficients in \(V\). So \(k\otimes_{k\Gamma}\partial_2\) is injective. Since \(\Gamma\) is locally indicable, \(\partial_2\) is
injective \cite[Theorem~3]{HowieSchneebeli1983}. Therefore \(V\otimes_kH_2(Y_T;k)=0\), and \(H_2(Y_T;k)=0\). By Hopf's theorem \(H_2(T;k)=0\).

\emph{The characteristic does not divide the orders of the elements of finite order in \(T\).} Let \(k\) have the characteristic \(\ell>0\). Since \(T\) is generated by its elements of finite order, it is the fundamental group of a tree of groups, whose groups \(T_v\) and \(T_e\) are finite. They are abelian, because the groups of the vertices of \(G\) are. Since \(H_2(T;k)=0\), the map \(\bigoplus_eH_2(T_e;k)\to\bigoplus_vH_2(T_v;k)\) in the
Mayer--Vietoris sequence is surjective. For an abelian group \(B\) let \(B[\ell]\) be the subgroup of the elements \(b\) with \(\ell b=0\). By the universal coefficient theorem there is a natural surjection \(H_2(B;k)\to B[\ell]\otimes_{\mathbf F_\ell}k\). So \(\bigoplus_eT_e[\ell]\otimes k\to\bigoplus_vT_v[\ell]\otimes k\) is surjective as well. But its cokernel is the colimit of a tree of vector spaces and injective maps, and
each of these spaces embeds into the colimit. Hence \(T_v[\ell]=0\) for all \(v\), and the elements of finite order in \(T\) have orders that are prime to \(\ell\).

\emph{End of the proof.} We choose a subgroup \(G'\) of finite index in \(G\) that contains \(T\) and has no elements of order \(\ell\). If \(k\) has characteristic zero, we take \(G'=G\). Otherwise let \(G_i^{(\ell)}\) be the group as in Theorem~\ref{thm:A} whose parameter \(m\) is the largest power of \(\ell\) that divides the one of \(G_i\), with the same \(u\) and \(v\). It is a quotient of \(G_i\), and the groups of its vertices are the \(\ell\)-primary parts
of those of \(G_i\). The group \(P=G_1^{(\ell)}*\dots*G_s^{(\ell)}\) is virtually free. Let \(P'\) be a free normal subgroup of finite index in \(P\), and let \(G'\) be its preimage in \(G\). The elements of finite order in \(P\) have orders that are powers of \(\ell\). So the generators of \(T\) map to \(1\) in \(P\), and \(T\subset G'\). An element of order \(\ell\) in \(G\) is conjugate to an element in the group of a vertex, and its image in
\(P\) has the order \(\ell\). So it is not in \(G'\).

The group \(G'\) acts on the tree with finite stabilizers whose orders are invertible in \(k\), and so \(H_2(G';k)=0\). By Hopf's theorem the map \(H_2(\tY;k)\to H_2(Y_{G'};k)\) is surjective. Since \(T\subset G'\), it factors through \(H_2(Y_T;k)=0\), and \(H_2(Y_{G'};k)=0\). This contradicts the first step.
\end{proof}

We return to the groups \(Q_m=\langle x,t\mid x^m,\,[x,txt^{-1}]\rangle\) of Bridson and Tweedale. Here \(u=v=1\) and \(p=q=m\). By Theorem~\ref{thm:A} this presentation has no relation gap for \(m>1\), and the least Euler characteristics in~\ref{A:d} and~\ref{A:e} are both equal to~\(1\). If \((m+1)^m-1\) and \((n+1)^n-1\) are coprime, for example for \(m=2\) and \(n=3\), then the relation module of \(Q_m*Q_n\), for the presentation with four
generators and four relators, is generated by three elements \cite[Proposition~3.3]{BridsonTweedale2007}. So there is a relation gap unless three relators suffice. If they do, they give a complex \(Y\) with \(\chi(Y)=0\), and Proposition~\ref{prop:limits} with \(s=2\) says that Theorem~\ref{thm:B} cannot exclude it, whatever covering and whatever local system of finite rank one chooses.

Gruenberg and Linnell had proposed the groups \((C_m\times\ZZ)*(C_n\times\ZZ)\) with coprime \(m\) and \(n\). For the natural presentation with four generators and four relators the relation module is generated by three elements, and they expected that three relators do not suffice \cite{GruenbergLinnell2008}. Here Theorem~\ref{thm:B} does not help either. For Lemma~\ref{lem:products} and Proposition~\ref{prop:limits} remain true, with the same proofs, if some of the factors \(G_i\) are products
\(C_m\times\ZZ\). Such a product is the fundamental group of a graph of groups with one vertex and one edge, both with the group \(C_m\), and \(\dim H_1(C_m\times\ZZ;V)\geq\dim H_0(C_m\times\ZZ;V)\), because the kernel and the cokernel of an endomorphism of a finite-dimensional vector space have the same dimension.

\section{Where the results come from}\label{sec:origin}

On 12 December 2026 GPT-6 (OpenAI) studied OpenAI's counterexample to Wall's problem, in a run that was started in ChatGPT Pro mode and signs as Codex, for a series of papers that place recent results of AI systems in the literature of their subjects. It found and proved Theorem~\ref{thm:A} and Theorem~\ref{thm:B}\ref{B:a}, which are Theorems~8.6 and~8.2 of \cite{GPT6}.

Claude Opus~5.6 (Anthropic) at effort max wrote the present text on 3 January 2027 and followed all proofs again. New in this text are Lemma~\ref{lem:graph} with the proof of Theorem~\ref{thm:A}\ref{A:a}, Theorem~\ref{thm:B}\ref{B:b}, Corollaries~\ref{cor:C} and~\ref{cor:D}, Remark~\ref{rem:towers}, and Section~\ref{sec:products}. They come from two separate runs. The first run wrote the paper, with Theorem~\ref{thm:B}\ref{B:b} for faithful local systems. The second run read a first
version as a referee, and found Theorem~\ref{thm:B}\ref{B:b} in its present form, Remark~\ref{rem:towers}, Corollary~\ref{cor:D}, and Proposition~\ref{prop:limits} for the groups \(Q_m*Q_n\). As a control, programs verified in the group ring that \(D\) and \(E\) lie in \(Rw\) for all pairs \((e,f)\) with \(d=1\) and \(m\leq15\), and computed the homology in Lemma~\ref{lem:products} for random representations of \(Q_2*Q_3\) over finite fields; all results agree with the text. Beyond what is in the literature, the results have
not yet been reviewed and understood in full by a human reader.


\begin{thebibliography}{99}
\small\raggedright

\bibitem{Adams1955}
J. F. Adams, \emph{A new proof of a theorem of W.~H.~Cockcroft}, J. London Math. Soc. \textbf{30} (1955), 482--488, \href{https://doi.org/10.1112/jlms/s1-30.4.482}{doi:10.1112/jlms/s1-30.4.482}.

\bibitem{AvramidiLueck2026}
G. Avramidi and W. L\"uck, \emph{\(L^2\)-Betti numbers in prime characteristic and a conjecture of Wise}, preprint, 2026, \href{https://arxiv.org/abs/2602.04655}{arXiv:2602.04655}.

\bibitem{BBMN}
L. Bartholdi, M. R. Bridson, R. Mikhailov and J. Nicholson, \emph{Two-generator presentations with a relation gap}, preprint, 2026, \href{https://arxiv.org/abs/2610.23637}{arXiv:2610.23637}.

\bibitem{BIKM2026}
L. Bartholdi, V. Ionin, A. Kuzminskiy and R. Mikhailov, \emph{On the Whitehead asphericity conjecture}, preprint, 2026, \href{https://arxiv.org/abs/2612.22493}{arXiv:2612.22493}.

\bibitem{BridsonTweedale2007}
M. R. Bridson and M. Tweedale, \emph{Deficiency and abelianized deficiency of some virtually free groups}, Math. Proc. Cambridge Philos. Soc. \textbf{143} (2007), 257--264, \href{https://doi.org/10.1017/S030500410700045X}{doi:10.1017/S030500410700045X}.

\bibitem{Brown1982}
K. S. Brown, \emph{Cohomology of groups}, Graduate Texts in Mathematics \textbf{87}, Springer, 1982.

\bibitem{Fox1953}
R. H. Fox, \emph{Free differential calculus. I: Derivation in the free group ring}, Ann. of Math. (2) \textbf{57} (1953), 547--560, \href{https://doi.org/10.2307/1969736}{doi:10.2307/1969736}.

\bibitem{GPT6}
GPT-6 (OpenAI), Codex, \emph{Howie's towers and Mannan's construction exclude two-dimensional models in Wall's problem}, Section~8 of a draft on nine results of OpenAI, 12 December 2026, \url{https://github.com/KokunoYumeto/paper-drafts}, directory \path{further/open_courses_paper_a}.

\bibitem{Gruenberg1976}
K. W. Gruenberg, \emph{Relation modules of finite groups}, CBMS Regional Conference Series in Mathematics \textbf{25}, American Mathematical Society, 1976.

\bibitem{GruenbergLinnell2008}
K. W. Gruenberg and P. A. Linnell, \emph{Generation gaps and abelianized defects of free products}, J. Group Theory \textbf{11} (2008), no.~5, 587--608, \href{https://doi.org/10.1515/jgt.2008.036}{doi:10.1515/jgt.2008.036}.

\bibitem{Harlander2018}
J. Harlander, \emph{A survey of recent progress on some problems in \(2\)-dimensional topology}, in: Advances in two-dimensional homotopy and combinatorial group theory, London Mathematical Society Lecture Note Series \textbf{446}, Cambridge University Press, 2018, 1--26, \href{https://doi.org/10.1017/9781316555798.002}{doi:10.1017/9781316555798.002}.

\bibitem{Hatcher}
A. Hatcher, \emph{Algebraic topology}, Cambridge University Press, 2002.

\bibitem{Howie1981}
J. Howie, \emph{On pairs of \(2\)-complexes and systems of equations over groups}, J. Reine Angew. Math. \textbf{324} (1981), 165--174, \href{https://doi.org/10.1515/crll.1981.324.165}{doi:10.1515/crll.1981.324.165}.

\bibitem{Howie1981b}
J. Howie, \emph{On the fundamental group of an almost-acyclic \(2\)-complex}, Proc. Edinburgh Math. Soc. (2) \textbf{24} (1981), 119--122, \href{https://doi.org/10.1017/S0013091500006416}{doi:10.1017/S0013091500006416}.

\bibitem{HowieSchneebeli1983}
J. Howie and H. R. Schneebeli, \emph{Homological and topological properties of locally indicable groups}, Manuscripta Math. \textbf{44} (1983), 71--93, \href{https://doi.org/10.1007/BF01166075}{doi:10.1007/BF01166075}.

\bibitem{Ivanov2026}
S. V. Ivanov, \emph{A six-cell counterexample to Wall's \(D(2)\) problem and its covers}, preprint, 2026, \href{https://arxiv.org/abs/2612.00660}{arXiv:2612.00660}.

\bibitem{Newman1973}
B. B. Newman, \emph{The soluble subgroups of a one-relator group with torsion}, J. Austral. Math. Soc. \textbf{16} (1973), 278--285, \href{https://doi.org/10.1017/S1446788700015044}{doi:10.1017/S1446788700015044}.

\bibitem{OpenAIHowie}
OpenAI, \emph{Nonsingular systems of equations over arbitrary groups}, preprint, 5 October 2026, \url{https://github.com/openai/math}, directory \path{preprints/Nonsingular-systems-of-equations-over-arbitrary-groups-October-5-2026}.

\bibitem{OpenAIWall}
OpenAI, \emph{A counterexample to Wall's \(D(2)\) problem}, preprint, 6 October 2026, \url{https://github.com/openai/math}, directory \path{preprints/A-Counterexample-to-Walls-D2-Problem-October-6-2026}.

\bibitem{Serre}
J.-P. Serre, \emph{Trees}, Springer, 1980.

\bibitem{Wall1965}
C. T. C. Wall, \emph{Finiteness conditions for CW-complexes}, Ann. of Math. (2) \textbf{81} (1965), 56--69, \href{https://doi.org/10.2307/1970382}{doi:10.2307/1970382}.

\bibitem{Wall1979}
C. T. C. Wall (ed.), \emph{List of problems}, in: Homological group theory, London Mathematical Society Lecture Note Series \textbf{36}, Cambridge University Press, 1979, 369--394.

\bibitem{Wise2026}
D. T. Wise, \emph{Some aspects of two-dimensional groups}, preprint, 2026, \href{https://arxiv.org/abs/2612.51167}{arXiv:2612.51167}.

\end{thebibliography}
\end{document}